\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newcommand{\Q}{\mathbb Q}

\newcommand{\HH}{\mathfrak H}
\newcommand{\im}{\operatorname{im}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{A maximally unipotent boundary with no rank-one attractors}
\author{Christopher D. Long}
\date{29 December 2026}
\hypersetup{pdftitle={A maximally unipotent boundary with no rank-one attractors},
pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Moore predicts that rank-one attractors are dense near maximal unipotent monodromy. In the locally complete three-parameter family obtained from the even sign quotient of three elliptic curves, one rational charge forces a second. The triple cusp satisfies all the maximal unipotence conditions of Morrison. The extreme plane is rational exactly when the three elliptic parameters belong to a common imaginary quadratic field. The exclusion of rank one extends to the entire connected deformation component by analytic continuation. A classical cubic covariant gives a second rational charge directly.
\end{abstract}

\section{The distinction between one charge and rank one}

For a smooth polarized Calabi--Yau threefold $X$ write
\[
 L_X=H^{3,0}(X)\oplus H^{0,3}(X),\qquad
 r(X)=\dim_{\Q}\bigl(L_X\cap H^3(X,\Q)\bigr).
\]
A nonzero rational vector in this intersection gives an integral charge after clearing denominators. The cup product on the plane is nondegenerate. Hence $r=1$ means there is a charge and every other charge at that point is proportional to it, as in \cite[\S8.1]{Moore}. We use this cohomological meaning throughout.

\begin{theorem}\label{thm}
There is a locally complete smooth projective family of simply connected Calabi--Yau threefolds with $h^{2,1}=3$ and a maximally unipotent normal crossing boundary point, in the sense of \cite[Definition 3]{Morrison}. Rank one occurs nowhere. Rank two is countable and analytically dense on the parameter space. Both statements about the ranks persist in local universal charts throughout its connected deformation component.
\end{theorem}

This contradicts the unrestricted assertion of \cite[Proposition 9.1.1, p.~57]{Moore} under the definition in that paper. The existence of many solutions with a prescribed integral charge only proves density of the union of the two ranks. In particular the special solutions in \cite[(9.17)--(9.19)]{Moore} do not exclude a second charge. The example has tensor product monodromy. The argument leaves open the case of full symplectic monodromy. The earlier example in \cite[Proposition 25]{Long} has no maximally unipotent limit.

The geometry is classical. We use the construction of Borcea in the form given by Cynk and Hulek \cite[\S2, especially p.~5]{CH} and Laterveer and Vial \cite[Theorem 1.1]{LV}. The rational-plane conclusion also fits Lam's work on symmetric variations \cite[Theorem 1.0.3 and its proof]{Lam}. We give a direct argument, so we need neither a general period theorem nor an asymptotic expansion.

\section{The family and its boundary}

Use three independently varying elliptic curves $E_i$ with full level four over the product of three connected modular curves. In the product of the three compactified curves, choose one cusp in each factor. Their triple point is a normal crossing of maximal depth. Write $S$ for the Kummer surface of $E_1\times E_2$, and $\iota$ for the involution induced by $(-1,1)$. Blow up $S\times E_3$ along the fixed locus of $(\iota,-1)$ and take the quotient by the lifted involution. This is the iterated crepant construction for the even sign quotient of $E_1\times E_2\times E_3$ \cite[Propositions 2.1--2.2 and Corollary 2.3]{CH}. All centres are relative smooth disjoint unions after the indicated level choice. The construction is projective and supplies a polarization locally, or one can use a relatively ample bundle.

Here are details checking the contribution of the resolution. The fixed curves of $\iota$ are the eight disjoint rational curves arising from the two sets of four coordinate elliptic curves over two-torsion. On each Kummer exceptional line the induced map is $[u:v]\mapsto[-u:v]$ and both fixed points already lie on these curves. Thus the last blowup has 32 rational curves as centres. On the two normal coordinates the sign is $(-1,-1)$, so the quotient of the blowup is smooth. The pullback of the invariant top form to the blowup has a simple zero along the exceptional divisor, exactly accounting for the ramification. It therefore descends without zeros. The invariant holomorphic one- and two-forms vanish.

In fact the quotient is simply connected. A fixed point $s\in S$ of $\iota$ gives a curve $\{s\}\times E_3$ whose strict transform still generates the fundamental group of the blowup. This follows from simple connectivity of the Kummer K3 surface and invariance of the fundamental group under blowups in smooth centres of complex codimension two, by general position and the simply connected exceptional fibres. The image of the curve factors through $E_3/\{\pm1\}\simeq\mathbf P^1$. The branched quotient surjects on fundamental groups. Indeed base a loop at a branch point, arrange that its open interval avoids the branch divisor, and lift there. Both ends extend to the unique point above the base point by properness.

The rational cohomology of a finite quotient is the invariant part, by the finite pushforward of the constant sheaf and exactness of averaging. The last blowup adds no degree-three cohomology because the centres have $H^1=0$. The sixteen exceptional classes on $S$ are invariant under $\iota$. Künneth and the first blowup therefore give the following isomorphism of rational variations, also computed in \cite[Lemma 2.4]{CH},
\begin{equation}\label{tensor}
 H^3(X,\Q)\simeq H^2(S,\Q)^-\otimes H^1(E_3,\Q)
 \simeq V_1\otimes V_2\otimes V_3,\qquad V_i=H^1(E_i,\Q).
\end{equation}
The pairing is a nonzero rational multiple of the tensor product of the alternating pairings by pullback and degree. Integral lattices need not coincide.

On a marked chart the top line has a generator
\begin{equation}\label{column}
 P(x,y,z)=(1,x)\otimes(1,y)\otimes(1,z),\qquad (x,y,z)\in\HH^3.
\end{equation}
The three first-order period variations are independent modulo this line, as one sees in the three single-factor coordinates. The dimension of $H^{2,1}$ in \eqref{tensor} is three. Contraction with the top form identifies the tangent space of the Kuranishi space with $H^{2,1}$. Thus the Kodaira--Spencer map is an isomorphism and the family gives full local deformation charts. Equivalently the map to a local embedding of the Kuranishi germ in its three-dimensional tangent space has invertible derivative. The polarization persists locally because $H^2(X,\mathcal O_X)=0$.

At the triple cusp take rational bases $e_i,f_i$ in which the logarithm $N_i$ on factor $i$ sends $f_i$ to $e_i$ and $e_i$ to zero, absorbing cusp widths. This is translation monodromy on an elliptic modular curve. On the tensor product each $N_i$ acts only in its indicated slot. Denote by $v_A$ the tensor with $f$ in the slots $A\subseteq\{1,2,3\}$ and $e$ elsewhere. For $N=\sum a_iN_i$, $a_i>0$, we have
\[
 N v_A=\sum_{i\in A}a_i v_{A\setminus\{i\}},\qquad
 N^3v_{123}=6a_1a_2a_3 v_\varnothing,\qquad N^4=0.
\]
From degree two to degree one (degree $|A|$) the matrix has determinant $\pm2a_1a_2a_3$. Hence the three spaces in \cite[Definition 3]{Morrison} are
\begin{align*}
 W_0=\im N^3&=\langle v_\varnothing\rangle,\\
 W_1=\im N^2\cap\ker N&=\langle v_\varnothing\rangle,\\
 W_2=\im N\cap\ker N^2&=\langle v_\varnothing,v_1,v_2,v_3\rangle.
\end{align*}
Indeed the degree-one part of $\im N^2$ is the line through $N^2v_{123}$ and the degree-two part of $\im N$ is the line through $Nv_{123}$. Neither contributes to the indicated kernel. Finally $N_i v_j=\delta_{ij}v_\varnothing$. Thus the three local monodromies are unipotent, the dimensions are $1,1,4$, and the last matrix is invertible.

\section{The exact rationality test}

We use the three binary quadratic forms of a cube \cite[\S2.1, p.~220]{Bh}, with the sign convention of \cite[(2.44)]{BDM}. We need no primitivity condition. The factorizations below recover each period parameter up to conjugation.

\begin{lemma}\label{test}
Suppose the top line is given by \eqref{column}, allowing any nonreal $x,y,z$. The attractor condition is equivalent to $x,y,z$ belonging to one imaginary quadratic field. Every such point has rank two.
\end{lemma}
\begin{proof}
A nonzero rational charge has the form
\[
 g=uP(x,y,z)+\bar uP(\bar x,\bar y,\bar z),\qquad u\ne0.
\]
Write $g_0,g_1$ for its two matrix slices in the first slot. Bilinearity of the determinant in the columns gives
\begin{equation}\label{det}
 \det(sg_0+tg_1)
 = |u|^2(y-\bar y)(z-\bar z)(s+tx)(s+t\bar x).
\end{equation}
The left side has rational coefficients, and the leading coefficient in $s$ is nonzero. Its discriminant is
\[
 \Delta=|u|^4(x-\bar x)^2(y-\bar y)^2(z-\bar z)^2<0.
\]
It is the same for the other two slicings. The roots in $s$ at $t=1$ are $-x,-\bar x$ in the first slicing, and similarly for $y,z$. The quadratic formula puts all three parameters in $\Q(\sqrt\Delta)$. Conversely, if the parameters lie in one imaginary quadratic field, expand $P$ in a rational basis $1,\sqrt{-d}$ of that field. The two rational coefficient vectors are independent since the first entry is $1$ and $x$ is nonreal. They span the extreme plane.
\end{proof}

Write the left side of \eqref{det} as $As^2+Bst+Ct^2$. The cubic covariant in \cite[(2.49)--(2.50)]{BDM}, with $a_{4i+2j+k}=g_{ijk}$, has slices
\begin{equation}\label{companion}
 h_0=2Ag_1-Bg_0,\qquad h_1=Bg_1-2Cg_0 .
\end{equation}
Substitution gives $h=\delta(uP-\bar u\bar P)$, where
$\delta=|u|^2(x-\bar x)(y-\bar y)(z-\bar z)$. The minor on coordinates $000,100$ of $(g,h)$ equals $2|u|^2(x-\bar x)\delta\ne0$. Thus $h$ gives a second rational charge even when $g_{000}=0$. Both charges become integral by clearing denominators in the actual cohomology lattice. The accompanying Lean file verifies this cubic identity and the nonzero minor in characteristic zero for two nonzero coefficients and distinct entries in each parameter pair.

\begin{proof}[Completion of the proof of Theorem~\ref{thm}]
The triples from $\Q(i)$ are dense in $\HH^3$, and the union over imaginary quadratic fields is countable. Lemma~\ref{test} therefore settles the original charts.

Continue the rational marking along a path through overlapping connected local universal charts. The equations of the Segre variety for the line in \eqref{column} are holomorphic identities. By the identity theorem they continue along the path, without any assertion of a global ordering of tensor factors. The cup pairing remains a fixed nonzero multiple of the product pairing. Since the top form pairs nontrivially with its conjugate, each of the three factor lines differs from its conjugate. It can therefore be uniquely normalized to have first coordinate $1$ in the transported rational basis. The three resulting nonreal parameters give local coordinates. Indeed the differential of the period line is injective by contraction with the top form, and the Segre variety and deformation space both have dimension three. Lemma~\ref{test} applies again in these coordinates. This proves the assertion on every chart.
\end{proof}

\paragraph{Scope.}
The theorem concerns exact Hodge planes and the usual large-complex-structure monodromy condition. It does not require the existence of a particular mirror, an identification of every integral tensor with an integral cohomology class, or a state-counting hypothesis. The unrestricted density claim also fails if one only asks for an open set near this boundary with any rank-one points.

\paragraph{Acknowledgment.}
Christopher D. Long directed the research. OpenAI Codex assisted with the arguments, source checks, formal calculation and writing. This is an AI-generated research draft for independent review.

\end{document}